\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Strict uniform stability in the rank metric and the infinite cyclic group},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\df}{\operatorname{def}}
\newcommand{\ds}{d_{\mathrm{str}}}
\newcommand{\dfl}{d_{\mathrm{flex}}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\E}{\mathbb E}
\newcommand{\oF}{\overline F}

\begin{document}
\title[Strict uniform stability in the rank metric]{Strict uniform stability in the rank metric and the infinite cyclic group}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 27, 2026}
\thanks{\textbf{AI disclosure.} AI systems generated the mathematical arguments, proofs and \LaTeX{} source under the contributor's supervision.
OpenAI ChatGPT developed the original criterion, the graph argument and the periodic examples over the rationals and finite fields.
Anthropic's Claude wrote the first manuscript, extended the results to further fields and groups, and reviewed the literature.
OpenAI Codex checked and revised the proofs and references and strengthened the separation in Theorem \ref{thm:Z} to the exact value $1$ throughout its range.
The proofs have not been independently refereed.}

\begin{abstract}
    Let $F$ be a field which is neither algebraically closed nor real closed.
    For arbitrarily large $n$ we construct maps $\varphi\colon\Z\to\GL_n(F)$ with multiplicative defect at most $2/n$ in the normalized rank metric.
    For every $T\in\GL_n(F)$ there is an integer $k$ for which $\varphi(k)-T^k$ is invertible.
    Thus the uniform distance from every representation of dimension $n$ is exactly $1$, while a representation of dimension $n+1$ is within $2/n$ after zero padding.
    If $F$ is a number field or is algebraic over a finite field, these maps can be chosen periodic.
    For an arbitrary field $F$ we prove that a group is strictly uniformly stable over $F$ if and only if it is flexibly uniformly stable and its finite-dimensional irreducible representations over $F$ have bounded dimension.
    Consequently, over algebraically closed and real closed fields the two notions coincide for $\Z$.
    Whether $\Z$ is stable over these fields remains unresolved here.
\end{abstract}

\subjclass[2020]{Primary 20C99; Secondary 15A03, 12F05, 20F69}
\keywords{rank metric, uniform stability, Ulam stability, almost representation, irreducible representation, real closed field}
\maketitle

\section{Introduction}

Let $F$ be a field and let $\Gamma$ be a group.
The \emph{defect} of a map $\varphi\colon\Gamma\to\GL_n(F)$ is
$$
    \df(\varphi)=\frac1n\sup_{g,h\in\Gamma}\rk\bigl(\varphi(gh)-\varphi(g)\varphi(h)\bigr).
$$
For two maps $\varphi,\psi\colon\Gamma\to\GL_n(F)$ put
$$
    \ds(\varphi,\psi)=\frac1n\sup_{g\in\Gamma}\rk\bigl(\varphi(g)-\psi(g)\bigr).
$$
If $\varphi$ and $\psi$ have dimensions $n$ and $m$, then $\dfl(\varphi,\psi)$ is defined in the same way after the smaller matrices are completed by zeros to the size of the larger ones, and the rank is divided by $\min(n,m)$.
The group $\Gamma$ is \emph{strictly uniformly stable over $F$} if for every $\varepsilon>0$ there is $\delta>0$ such that for all $n$ and all $\varphi\colon\Gamma\to\GL_n(F)$ with $\df(\varphi)\le\delta$ there is a representation $\psi\colon\Gamma\to\GL_n(F)$ with $\ds(\varphi,\psi)\le\varepsilon$.
If instead one asks for a representation $\psi$ of some finite dimension with $\dfl(\varphi,\psi)\le\varepsilon$, then $\Gamma$ is \emph{flexibly uniformly stable over $F$}.
These are the definitions of Bachner \cite{Ba2024}.
They follow the work on linear sofic groups \cite{ArPa2017} and on stability in permutations \cite{BeCh2023}.
The defect is measured uniformly over the group, in contrast to the pointwise stability studied for instance in \cite{ElGr2021}.

For a finite group $\Gamma$ the choice $\delta=\varepsilon/|\Gamma|^2$ suffices for strict uniform stability.
Mallahi-Karai and Mohammadi Yekta prove this over $\C$ and ask about the dependence on the order of the group \cite[Proposition 6.2 and Remark 6.3 in the preprint]{MaYe2025}.
Their argument works over every field.
Indeed, the common kernel of the $|\Gamma|^2$ multiplicative errors has codimension at most $|\Gamma|^2\delta n$.
If $x$ belongs to this kernel, then
$$
    \varphi(g)\varphi(h)\varphi(k)x=\varphi(ghk)x=\varphi(gh)\varphi(k)x ,
$$
so the kernel is invariant and the restriction is a representation.
One extends it by the trivial representation on a complement.

For infinite groups the situation is different.
Bachner \cite[Remark 2.3]{Ba2024} noted that it was unknown whether $\Z$ is uniformly stable over any field.
We give a negative answer for strict stability over all but two types of fields.

\begin{theorem}\label{thm:Z}
    Let $F$ be a field which is neither algebraically closed nor real closed.
    For infinitely many $n$ there are a map $\varphi\colon\Z\to\GL_n(F)$ with $\varphi(0)=I$ and an irreducible representation $\rho\colon\Z\to\GL_{n+1}(F)$ such that
    $$
        \df(\varphi)\le\frac2n,\qquad \dfl(\varphi,\rho)\le\frac2n,
    $$
    but $\ds(\varphi,\psi)=1$ for every representation $\psi\colon\Z\to\GL_n(F)$.
    In particular, $\Z$ is not strictly uniformly stable over $F$.
\end{theorem}

The distance is maximal even though a change of dimension by one suffices to approximate the map.
Equivalently, for each $T\in\GL_n(F)$ some $\varphi(k)-T^k$ is invertible.
The integer $k$ may depend on $T$.

\begin{theorem}\label{thm:closed}
    Let $F$ be algebraically closed or real closed.
    Then $\Z$ is strictly uniformly stable over $F$ if and only if it is flexibly uniformly stable over $F$.
\end{theorem}

For algebraically closed fields of characteristic zero Bachner observed this for all free abelian groups \cite[Remark 2.3]{Ba2024}.
We do not settle stability over $\C$ or $\mathbb R$.
Over either type of field in Theorem \ref{thm:closed}, a flexible error of at most $2/n$ implies a strict error of at most $6/n$, as we shall see.
This excludes the examples of Theorem \ref{thm:Z} for $n>6$.

In the following cases the maps can also be chosen periodic.

\begin{theorem}\label{thm:periodic}
    Let $F$ be a number field or a field algebraic over a finite field, and assume that $F$ is not algebraically closed.
    The maps $\varphi$ in Theorem \ref{thm:Z} can be chosen periodic.
    If $F$ is a number field, one can take $n=p-2$ and period $p$ for every prime $p\ge5$ unramified in $F$.
\end{theorem}

Each periodic map descends to a finite cyclic group, and every representation of that group pulls back to a representation of $\Z$.
So over these fields the dependence of $\delta$ on the order of the group cannot be removed even for cyclic groups.

The mechanism behind Theorem \ref{thm:Z} is that $\Z$ has irreducible representations of large dimension.
We say that a class $\mathcal G$ of groups is strictly or flexibly uniformly stable over $F$ if in the definition $\delta$ can be chosen for all groups in $\mathcal G$ at once.
Let $D(\mathcal G,F)\in\{1,2,\dots,\infty\}$ be the supremum of the dimensions of the finite-dimensional irreducible representations over $F$ of the groups in $\mathcal G$.
We do not require absolute irreducibility.

\begin{theorem}\label{thm:criterion}
    A nonempty class $\mathcal G$ of groups is strictly uniformly stable over a field $F$ if and only if it is flexibly uniformly stable over $F$ and $D(\mathcal G,F)<\infty$.
    More precisely, the following holds.
    \begin{enumerate}
        \item If $D=D(\mathcal G,F)<\infty$, $\varphi$ is a map from a group in $\mathcal G$ to $\GL_n(F)$ and $\psi$ is a representation of that group with $\dfl(\varphi,\psi)\le\eta$, then there is a representation $\sigma$ of dimension $n$ with $\ds(\varphi,\sigma)\le(D+1)\eta$.
        \item If a group $\Gamma$ has an irreducible representation $\rho$ of dimension $n+1\ge2$ over $F$, then there is $\varphi\colon\Gamma\to\GL_n(F)$ with $\df(\varphi)\le2/n$, $\dfl(\varphi,\rho)\le2/n$ and $\ds(\varphi,\sigma)\ge\lfloor n/2\rfloor/n$ for every representation $\sigma$ of dimension $n$.
    \end{enumerate}
\end{theorem}

Akhtiamov and Dogon proved that a group with finite-dimensional irreducible unitary representations of unbounded dimension is not uniformly stable in the normalized Hilbert--Schmidt norm \cite[Proposition 2.3 in the preprint]{AkDo2022}.
They also showed that a finitely generated residually finite group is uniformly stable in that norm if and only if it is virtually abelian.
For permutations, Becker and Chapman \cite[Section 4]{BeCh2023} showed that a transitive action on $n$ points gives, after one point is deleted, a map with defect at most $2/(n-1)$ and distance at least $\frac12-\frac1{n-1}$ from every action on $n-1$ points.
Part (2) is an analogue of these results in the rank metric.
We assume neither semisimplicity of $\sigma$ nor the existence of an invariant inner product.
We compare the translates of a graph in the direct sum of the two representation spaces.
Part (1) is related to \cite[Corollary 2.2]{Ba2024}.

For the class of all finite groups, discussed in \cite[Remark 2.4]{Ba2024}, Theorem \ref{thm:criterion} gives a negative answer over every field.

\begin{corollary}\label{cor:finite}
    The class of all finite groups is not strictly uniformly stable over any field.
\end{corollary}

Finally, we combine Theorems \ref{thm:Z} and \ref{thm:criterion} for residually finite groups.

\begin{theorem}\label{thm:groups}
    Let $F$ be a field of characteristic zero and let $\Gamma$ be an infinite, finitely generated, residually finite group.
    Then $\Gamma$ is strictly uniformly stable over $F$ if and only if the following three conditions hold.
    \begin{enumerate}
        \item $\Gamma$ is flexibly uniformly stable over $F$.
        \item $\Gamma$ is virtually abelian.
        \item $F$ is algebraically closed or real closed.
    \end{enumerate}
\end{theorem}

Infiniteness is needed only for condition (3).
We use characteristic zero to deduce virtual abelianness from a bound on irreducible dimensions, an implication which can fail in positive characteristic (Remark \ref{rem:grig}).
The following consequence of Theorem \ref{thm:criterion} holds in every characteristic.

\begin{corollary}\label{cor:virtual}
    Let $F$ be a field which is neither algebraically closed nor real closed.
    If a group $\Gamma$ has a subgroup of finite index which admits a surjective homomorphism onto $\Z$, then $\Gamma$ is not strictly uniformly stable over $F$.
\end{corollary}

Section \ref{sec:criterion} contains the proof of Theorem \ref{thm:criterion}.
In Section \ref{sec:fields} we discuss the dimensions of irreducible representations.
Sections \ref{sec:Z} and \ref{sec:periodic} give the constructions for Theorems \ref{thm:Z} and \ref{thm:periodic}.

\section{Irreducible representations and the change of dimension}\label{sec:criterion}

\subsection{Compression to a hyperplane}
Let $V$ be a vector space of dimension $n+1\ge2$ over $F$, let $U\subset V$ be a subspace of dimension $n$ and let $i\colon U\to V$ be the inclusion.
For $A\in\GL(V)$ the subspace $K_A=U\cap A^{-1}U$ has codimension at most $1$ in $U$, and $A$ maps it injectively into $U$.
Hence there is $A'\in\GL(U)$ which agrees with $A$ on $K_A$.
We call every such $A'$ a \emph{compression} of $A$.
Whenever we compare matrices on $U$ and $V$ by zero padding, we use a basis of $V$ extending the chosen basis of $U$.
The projected compression $PAi$ of \cite[Lemma 2.1]{Ba2024}, where $P\colon V\to U$ satisfies $Pi=I$, is a compression in our sense whenever it is invertible.
For singular $PAi$ we use an invertible extension on $U$ of the restriction to $K_A$.

\begin{lemma}\label{lem:compression}
    Let $\rho\colon\Gamma\to\GL(V)$ be a representation and let $\varphi(g)\in\GL(U)$ be a compression of $\rho(g)$ for every $g\in\Gamma$.
    Then $\df(\varphi)\le2/n$, $\dfl(\varphi,\rho)\le2/n$, and $\rk(\rho(g)i-i\varphi(g))\le1$ for every $g$.
\end{lemma}

\begin{proof}
    The last claim is clear.
    If $x\in U$ and both $\rho(h)x$ and $\rho(gh)x$ belong to $U$, then $\varphi(h)x=\rho(h)x$ and $\varphi(g)\varphi(h)x=\rho(gh)x=\varphi(gh)x$.
    These are two linear conditions on $x$, which gives the bound for the defect.
    In a basis of $V$ which extends a basis of $U$, the matrices of $\rho(g)$ and $\varphi(g)\oplus0$ agree on $K_{\rho(g)}$, which has codimension at most $2$ in $V$.
\end{proof}

\subsection{Separation}
The following lemma is the main step in part (2) of Theorem \ref{thm:criterion}.

\begin{lemma}\label{lem:graph}
    Let $\rho\colon\Gamma\to\GL(V)$ be an irreducible representation of dimension $d$, let $\sigma\colon\Gamma\to\GL(U)$ be any representation of dimension $n$ with $0<n<d$, and let $i\colon U\to V$ be linear and injective.
    Then
    $$
        \sup_{g\in\Gamma}\rk\bigl(\rho(g)i-i\sigma(g)\bigr)\ge\frac{nd}{n+d}>\frac n2 .
    $$
\end{lemma}

\begin{proof}
    Let $r$ be the left-hand side and let $\Gamma$ act on $X=U\oplus V$ by $\sigma\oplus\rho$.
    Let $A\subset X$ be the graph of $i$.
    Then $gA$ is the graph of $\rho(g)i\sigma(g)^{-1}$, so
    \begin{equation}\label{eq:orbit}
        \dim(A\cap gA)\ge n-r\qquad\text{for all }g\in\Gamma .
    \end{equation}
    We claim that every invariant subspace $W\subset X$ satisfies
    \begin{equation}\label{eq:slope}
        \dim(A\cap W)\le\frac n{n+d}\dim W .
    \end{equation}
    The projection of $W$ to $V$ is $0$ or $V$, because $\rho$ is irreducible.
    If it is $0$, then $A\cap W=0$, since $i$ is injective.
    If it is $V$, then $\dim W\ge d>n$, so $W\cap(0\oplus V)\ne0$ and therefore $0\oplus V\subset W$.
    Since $A\cap(0\oplus V)=0$, we get $\dim(A\cap W)\le\dim W-d$.
    This is at most $\frac n{n+d}\dim W$, because $\dim W\le n+d$.

    We consider finite nonempty lists $\mathbf W=(W_1,\dots,W_k)$ of subspaces of $X$, with repetitions allowed, such that
    \begin{equation}\label{eq:lists}
        \E_j\dim W_j=n,\qquad\E_j\dim(gA\cap W_j)\ge n-r\quad\text{for all }g\in\Gamma ,
    \end{equation}
    where $\E_j$ is the average over the positions.
    By \eqref{eq:orbit} the list $(A)$ has this property.
    If two entries $P,Q$ of a list are replaced by $P\cap Q$ and $P+Q$, then \eqref{eq:lists} is preserved, because $\dim P+\dim Q=\dim(P\cap Q)+\dim(P+Q)$ and
    $$
        (gA\cap P)+(gA\cap Q)\subset gA\cap(P+Q).
    $$
    The sum of the squares of the dimensions increases in this operation by
    \begin{equation}\label{eq:gain}
        2\bigl(\dim P-\dim(P\cap Q)\bigr)\bigl(\dim Q-\dim(P\cap Q)\bigr).
    \end{equation}
    This is positive if $P$ and $Q$ are incomparable.
    Hence finitely many such operations turn any list into a list whose entries form a chain.

    Let $M$ be the supremum of $\E_j(\dim W_j)^2$ over all lists with \eqref{eq:lists}, and let $\varepsilon>0$.
    Choose a list $\mathbf W$ with $\E_j(\dim W_j)^2>M-\varepsilon$ whose entries form a chain.
    For $g\in\Gamma$ the list $(W_1,\dots,W_k,gW_1,\dots,gW_k)$ satisfies \eqref{eq:lists} and has the same mean square.
    Replace each pair $W_j,gW_j$ by its intersection and sum.
    By \eqref{eq:gain} and $\dim W_j=\dim gW_j$ the mean square increases by
    $$
        \E_j\bigl(\dim W_j-\dim(W_j\cap gW_j)\bigr)^2 ,
    $$
    which is at least the proportion of $j$ with $gW_j\ne W_j$.
    By the choice of $\mathbf W$ this proportion is smaller than $\varepsilon$, for every $g\in\Gamma$.
    The chain contains at most $n+d+1$ different subspaces.
    For each of them which is not invariant we choose one $g$ which moves it.
    It follows that the proportion of the positions $j$ for which $W_j$ is not invariant is at most $(n+d+1)\varepsilon$.
    We apply \eqref{eq:slope} to the invariant entries and the trivial bound $n$ to the other ones.
    By \eqref{eq:lists} with $g=1$,
    $$
        n-r\le\E_j\dim(A\cap W_j)\le\frac n{n+d}\cdot n+n(n+d+1)\varepsilon .
    $$
    As $\varepsilon\to0$, we obtain $r\ge n-\frac{n^2}{n+d}=\frac{nd}{n+d}$.
\end{proof}

The weaker estimate $r\ge\lfloor n/2\rfloor+1$ also follows from the finite-rank theorem of Polishchuk and Ryan \cite[Theorem 4.3]{PoRy2026}.
Indeed, \eqref{eq:slope} implies that for every invariant $W$,
$$
    n+\dim W-2\dim(A\cap W)\ge n .
$$
In particular $A$ is not invariant, so $r\ge1$.
Applied to the orbit of $A$, their theorem gives an invariant $W$ for which the left-hand side is at most $2r-1$.

\begin{proof}[Proof of Theorem \ref{thm:criterion}]
    \emph{Part (2).}
    Let $\varphi$ consist of compressions of $\rho(g)$ to a hyperplane $U$.
    Lemma \ref{lem:compression} gives the first two estimates.
    Let $\sigma$ be a representation on $U$.
    By Lemma \ref{lem:graph} with $d=n+1$, some $g$ satisfies $\rk(\rho(g)i-i\sigma(g))\ge\lfloor n/2\rfloor+1$.
    Since $\rk(\rho(g)i-i\varphi(g))\le1$, we get $\rk(\varphi(g)-\sigma(g))\ge\lfloor n/2\rfloor$.

    \emph{Part (1).}
    Let $m=\dim\psi$.
    The ranks of invertible matrices of sizes $m$ and $n$ differ by $|m-n|$, so $|m-n|\le\eta\min(m,n)$.
    If $m\le n$, let $\sigma$ be the direct sum of $\psi$ and the trivial representation of dimension $n-m$.
    Then $\rk(\varphi(g)-\sigma(g))\le\eta m+(n-m)\le2\eta n$.

    Let $m=n+k$ with $k\ge1$, and identify $F^n$ with the subspace $V_0\subset F^m$ of the first $n$ coordinates.
    Let $S$ be the largest term of dimension at most $n$ in a composition series of $\psi$, and let $t=\dim S$.
    The next quotient of the series is irreducible, so $n-t\le D-1$.
    There is an injective linear map $j\colon S\to V_0$ which is the identity on $S\cap V_0$.
    We transport $\psi|_S$ to $j(S)$ and add a trivial representation on a complement of $j(S)$ in $V_0$.
    This defines a representation $\sigma$ on $V_0$.

    Fix $g$ and let $x\in S\cap V_0$ satisfy $\psi(g)x=\varphi(g)x$, where $\varphi(g)$ is completed by zeros.
    Then $\psi(g)x\in S\cap V_0$, so $\sigma(g)x=\psi(g)x=\varphi(g)x$.
    The codimension in $V_0$ of the space of such $x$ is at most $(m-t)+\eta n$.
    Since $k\ge1$ and $k\le\eta n$,
    $$
        \ds(\varphi,\sigma)\le\eta+\frac{k+D-1}n\le\eta+\frac{Dk}n\le(D+1)\eta .
    $$

    \emph{The equivalence.}
    A strictly uniformly stable class is flexibly uniformly stable by definition.
    If $D(\mathcal G,F)=\infty$, then part (2) gives maps with defect tending to $0$ and strict distance at least $1/3$ from all representations, for $n\ge2$, so the class is not strictly uniformly stable.
    If $D(\mathcal G,F)<\infty$ and the class is flexibly uniformly stable, then part (1) shows that it is strictly uniformly stable.
\end{proof}

\section{Dimensions of irreducible representations}\label{sec:fields}

We write $D(\Gamma,F)$ for $D(\{\Gamma\},F)$.
A finite-dimensional irreducible representation of $\Z$ over $F$ is a simple module over $F[X,X^{-1}]$ of finite dimension.
It has the form $F[X]/(f)$ for an irreducible polynomial $f\ne X$, so $D(\Z,F)$ is the supremum of the degrees of irreducible polynomials over $F$.

\begin{lemma}\label{lem:fields}
    The number $D(\Z,F)$ is finite if and only if $F$ is algebraically closed or real closed.
    In these cases $D(\Z,F)$ is equal to $1$ and $2$, respectively.
\end{lemma}

\begin{proof}
    Assume that the irreducible polynomials over $F$ have bounded degrees.
    If $\operatorname{char}F=p>0$ and $a\in F$ is not a $p$-th power, then $X^{p^s}-a$ is irreducible for every $s\ge1$.
    Indeed, for a root $\alpha$ the minimal polynomial is $(X-\alpha)^m$ over $\oF$.
    Writing $m=p^e u$ with $p\nmid u$, the coefficient of $X^{m-p^e}$ is $-u\alpha^{p^e}$, so $\alpha^{p^e}\in F$ and $e\ge s$.
    Thus bounded degrees force $F$ to be perfect.
    Every finite extension of $F$ is now simple, so its degree is bounded by the same constant.
    A finite subextension of $\oF/F$ of maximal degree must be $\oF$ itself.
    By the Artin--Schreier theorem \cite[Theorem 3.1]{Conrad2026ArtinSchreier}, either $F=\oF$ or $F$ is real closed with $[\oF:F]=2$.
    See also \cite[Chapter VI, Corollary 9.3]{La2002}.
    Conversely, these two types of fields have $D(\Z,F)=1$ and $2$, respectively.
\end{proof}

Theorem \ref{thm:closed} follows from Lemma \ref{lem:fields} and Theorem \ref{thm:criterion}.
The strict error is at most $2\eta$ in the algebraically closed case and at most $3\eta$ in the real closed case, if the flexible error is $\eta$.

\begin{lemma}\label{lem:subgroup}
    If $\Delta$ is a subgroup of finite index in $\Gamma$, then $D(\Delta,F)\le D(\Gamma,F)$.
\end{lemma}

\begin{proof}
    Let $\tau$ be a finite-dimensional irreducible representation of $\Delta$ and let $\rho$ be an irreducible quotient of the representation of $\Gamma$ induced from $\tau$.
    By Frobenius reciprocity there is a nonzero $\Delta$-map from $\tau$ to $\rho|_\Delta$.
    It is injective, so $\dim\tau\le\dim\rho$.
\end{proof}

\begin{proof}[Proof of Corollary \ref{cor:virtual}]
    Let $\Delta\subset\Gamma$ be a subgroup of finite index which maps onto $\Z$.
    By Lemmas \ref{lem:fields} and \ref{lem:subgroup}, $\infty=D(\Z,F)\le D(\Delta,F)\le D(\Gamma,F)$.
    We apply Theorem \ref{thm:criterion}.
\end{proof}

\begin{proof}[Proof of Corollary \ref{cor:finite}]
    Let $m\ge2$ be nonzero in $F$.
    The symmetric group on $m$ letters acts irreducibly on
    $$
        W=\{x\in F^m:x_1+\cdots+x_m=0\}.
    $$
    Indeed, every nonzero vector in $W$ has two unequal coordinates.
    Subtracting its image under the corresponding transposition gives a nonzero multiple of $e_i-e_j$.
    The translates of this difference span $W$.
    Since $\dim W=m-1$ and we may take $m$ arbitrarily large, Theorem \ref{thm:criterion} applies.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:groups}]
    By Theorem \ref{thm:criterion} it suffices to show that $D(\Gamma,F)<\infty$ if and only if (2) and (3) hold.

    Let $\Gamma$ have an abelian subgroup $\Delta$ of index $b$.
    An irreducible representation of $\Gamma$ of finite dimension over $\oF$ contains a common eigenvector of $\Delta$, whose orbit spans a space of dimension at most $b$.
    So $D(\Gamma,\oF)\le b$.
    If $F$ is real closed and $\rho$ is irreducible over $F$, let $W$ be an irreducible subrepresentation of $\rho\otimes_F\oF$.
    The sum of $W$ and its conjugate is nonzero and defined over $F$.
    By irreducibility over $F$ it is the entire scalar extension, so $\dim\rho\le2b$.

    Conversely, let $D(\Gamma,F)=D<\infty$.
    Let $\tau$ be an irreducible representation over $\oF$ of a finite quotient $Q$ of $\Gamma$.
    The algebra $\oF[Q]=F[Q]\otimes_F\oF$ is semisimple, so $\tau$ is contained in $\rho\otimes_F\oF$ for an irreducible representation $\rho$ of $Q$ over $F$, and $\dim\tau\le D$.
    The field generated over $\Q$ by the entries of all the matrices of $\tau$ is finitely generated and embeds in $\C$.
    We may therefore apply the argument of Akhtiamov and Dogon \cite[Section 2]{AkDo2022}.
    Indeed, by Jordan's theorem there is $C=C(D)$ such that the image of $\Gamma$ in every irreducible representation of a finite quotient has an abelian subgroup of index at most $C$.
    The group $\Gamma$ has only finitely many subgroups of index at most $C$.
    Their intersection $\Delta$ has finite index and abelian image in all these representations, so its commutator subgroup is trivial.
    Indeed, residual finiteness separates elements by finite quotients, and the regular representation of each quotient is faithful and semisimple.
    Since $\Gamma$ is infinite and finitely generated, $\Delta$ is an infinite finitely generated abelian group, and it maps onto $\Z$.
    By Lemma \ref{lem:subgroup}, $D(\Z,F)\le D(\Delta,F)\le D$, and Lemma \ref{lem:fields} gives (3).
\end{proof}

\begin{remark}\label{rem:grig}
    Let $\Gamma$ be the first Grigorchuk group \cite{Gr1980}, which is an infinite, finitely generated, residually finite $2$-group.
    Let $F$ be a field of characteristic $2$.
    A finitely generated torsion subgroup of $\GL_n(F)$ is finite by the theorem of Burnside and Schur.
    So every finite-dimensional representation of $\Gamma$ over $F$ factors through a finite $2$-group.
    In a nontrivial finite $2$-group a central involution has a nonzero fixed space in characteristic $2$.
    On an irreducible module this fixed space is the whole module, so induction on the order of the group gives triviality.
    Thus $D(\Gamma,F)=1$ for all fields of characteristic $2$, although $\Gamma$ is not virtually abelian.
    Indeed, a finitely generated virtually abelian torsion group is finite.
    Here Theorem \ref{thm:criterion} identifies strict and flexible uniform stability, but this argument does not decide either property.
    Thus the example concerns only the implication from bounded dimensions to virtual abelianness.
\end{remark}

\section{Maximal separation for the integers}\label{sec:Z}

In all our examples $V=F(\alpha)$ has degree $n+1$ over $F$ and $A$ is multiplication by $\alpha\ne0$.
The representation $\rho(k)=A^k$ of $\Z$ on $V$ is irreducible.
We fix a hyperplane $U$ with inclusion $i\colon U\to V$ and take $\varphi(k)$ to be a compression of $A^k$ to $U$.
This forces $\varphi(0)=I$ and gives both upper bounds in Theorem \ref{thm:Z} by Lemma \ref{lem:compression}.
It remains to make $\varphi(k)-T^k$ invertible for at least one $k$ for each $T\in\GL(U)$.
The choice of the compressions must be made before $T$ is given.

We treat imperfect fields and perfect fields not algebraic over a finite field in this section.
Fields algebraic over a finite field will be covered by the periodic construction in Section \ref{sec:periodic}.

\subsection{Imperfect fields}
Let $\operatorname{char}F=p>0$ and choose $a\in F$ which is not a $p$-th power.
For $s\ge1$ put $n=p^s-1$ and let $\alpha^{p^s}=a$.
As in Lemma \ref{lem:fields}, $\alpha$ has degree $n+1$.
At $k=p^s$ every compression is $aI$.
If $aI-T^k$ were singular, some eigenvalue $\lambda$ of $T$ would satisfy $\lambda^{p^s}=a$.
This forces $\lambda=\alpha$, whereas every eigenvalue of $T$ has degree at most $n$.
In this case even the integer $k$ is independent of $T$.

\subsection{Two algebraic lemmas}
We shall use the independence of exponential polynomials, first for projected powers and then for periodic maps over number fields.

\begin{lemma}\label{lem:sequences}
    Let $S$ be a finite set of distinct nonzero elements of a field $L$.
    For $\gamma\in S$ let $Q_\gamma\in L[X]$, assumed constant if $L$ has positive characteristic.
    If
    $$
        \sum_{\gamma\in S}Q_\gamma(l)\gamma^l=0\qquad(l=0,1,\dots),
    $$
    then all the polynomials $Q_\gamma$ vanish.
\end{lemma}

\begin{proof}
    Let $H$ denote the forward shift on sequences and choose $b$ larger than all the degrees.
    On a term with base $\gamma$, $H-\gamma$ takes a finite difference of its polynomial factor and multiplies it by $\gamma$.
    For $\beta\ne\gamma$, $H-\beta$ preserves the degree of a nonzero polynomial factor and multiplies its leading coefficient by $\gamma-\beta$.
    Applying $\prod_{\beta\in S\setminus\{\gamma\}}(H-\beta)^b$ leaves only the term with base $\gamma$.
    A nonzero polynomial in characteristic zero cannot vanish at all nonnegative integers, and in positive characteristic the surviving polynomial is constant.
\end{proof}

We next choose a generator whose conjugates satisfy no multiplicative relation.
The idea is to translate a primitive element so that exactly one conjugate vanishes modulo a suitable maximal ideal.

\begin{lemma}\label{lem:independent}
    Let $F$ be a field which is not algebraic over a finite field and let $E/F$ be a finite separable extension of degree $d\ge2$.
    For every generator $\theta$ of $E/F$ there is $c\in F$ such that the $d$ conjugates of $\alpha=\theta-c$ are multiplicatively independent.
\end{lemma}

\begin{proof}
    Let $\theta_1=\theta,\dots,\theta_d$ be the conjugates over $F$.
    Choose a finitely generated infinite subfield of $F$ containing the coefficients of the minimal polynomial of $\theta$ over $F$.
    In positive characteristic we can include a transcendental element to ensure infinitude.
    Let $t_1,\dots,t_r$ be a transcendence basis of this subfield over its prime field.
    Write $R=\Z[t_1,\dots,t_r]$ in characteristic zero and $R=\Fp[t_1,\dots,t_r]$ in characteristic $p>0$, and put $K=\operatorname{Frac}(R)$.
    The domain $R$ is infinite and has only finitely many units.

    Let $h\in K[X]$ be the monic minimal polynomial of $\theta_1$ over $K$.
    The $\theta_j$ and the inverses of all differences $\theta_j-\theta_b$ with $j\ne b$ are algebraic over $K$.
    By clearing denominators in their monic equations, choose $0\ne a\in R$ so that these elements are integral over $S=R[1/a]$ and $H=ah\in R[X]$.
    Let $B$ be the ring generated by these elements over $S$.

    We find $c\in R$ for which $h(c)$ is a nonunit of $S$.
    Since $H(0)\ne0$, the polynomial
    $$
        G(Y)=\frac{H(aH(0)Y)}{H(0)}
    $$
    is nonconstant and belongs to $1+aY R[Y]$.
    Choose $y\in R$ for which $G(y)$ is nonzero and is not a unit of $R$.
    It remains a nonunit in $S$, since $G(y)\equiv1\bmod a$ and thus no maximal ideal of $R$ containing $G(y)$ contains $a$.
    Thus $c=aH(0)y$ works, as $h(c)=h(0)G(y)$.

    Since $h$ is monic, $S[\theta_1]\simeq S[X]/(h)$.
    Its quotient by $(\theta_1-c)$ is $S/(h(c))\ne0$.
    By lying over for the integral extension $S[\theta_1]\subset B$, there is a maximal ideal of $B$ containing $\theta_1-c$.
    It contains no other $\theta_j-c$, since all pairwise differences are units.
    In a relation $\prod_j(\theta_j-c)^{m_j}=1$ with $m_j\in\Z$, moving negative powers to the other side and reducing modulo this ideal forces $m_1=0$.
    For each $j$ an automorphism over $F$ takes $\theta_j$ to $\theta_1$.
    Applying the same reduction to the transformed relation gives $m_j=0$.
\end{proof}

\subsection{Perfect fields not algebraic over a finite field}
Suppose that $F$ is such a field and is neither algebraically closed nor real closed.
By Lemmas \ref{lem:fields} and \ref{lem:independent} we can take arbitrarily large $d=n+1$ and a generator $\alpha$ with multiplicatively independent conjugates $\alpha_1,\dots,\alpha_d$.
Fix a projection $P\colon V\to U$ with $Pi=I$.
For every $k\in\Z$ put
$$
    B_k=PA^ki .
$$
Take $\varphi(k)=B_k$ whenever $B_k$ is invertible, and choose any compression of $A^k$ otherwise.
We show that for every $T\in\GL(U)$ there exists $k\ge1$ with
\begin{equation}\label{eq:product}
    \det B_k\cdot\det(B_k-T^k)\ne0 .
\end{equation}
The first factor ensures that the second one tests the actual value of $\varphi(k)$.

Work over $\oF$ and write $\mu_1,\dots,\mu_n$ for the eigenvalues of $T$, with multiplicity.
Let $\Lambda$ be the multiplicative group generated by these eigenvalues and $\Theta$ the group generated by $\Lambda$ and the $\alpha_j$.
No positive power of any $\alpha_j$ belongs to $\Lambda$.
Indeed, $\Lambda$ is invariant under $\Gal(\oF/F)$, so it would contain the same powers of all $d$ conjugates, which are multiplicatively independent, although $\Lambda$ has at most $n$ generators.
Consequently there is a homomorphism
$$
    \omega\colon\Theta\to\Z,\qquad
    \omega(\Lambda)=0,\qquad \omega(\alpha_j)\ne0\quad(1\le j\le d).
$$
To see this, pass to the finitely generated free abelian group obtained by dividing $\Theta/\Lambda$ by its torsion.
The images of the $\alpha_j$ are nonzero.
A rational linear functional avoiding the finitely many corresponding hyperplanes, multiplied by a common denominator, gives $\omega$.

Let $N=1$ in characteristic zero and take $N$ to be a power of the characteristic with $N\ge n$ otherwise.
Choose an eigenbasis for $A$ and a Jordan basis for $T$.
Then for $l\ge0$,
$$
    A^{Nl}=\diag(\alpha_1^{Nl},\dots,\alpha_d^{Nl}),\qquad
    T^{Nl}=R(l)\diag(\mu_1^{Nl},\dots,\mu_n^{Nl}),
$$
where $R(l)$ is a polynomial matrix with $R(0)=I$.
This follows from the binomial formula in characteristic zero.
In positive characteristic $R(l)=I$ since the $N$-th power kills the unipotent part.

Suppose that \eqref{eq:product} fails for all $k\ge1$.
For $k=Nl$ the product then vanishes for all $l\ge0$, including $l=0$.
Expanding it and collecting terms with the same base gives a finite sum
$$
    \sum_{\gamma\in\Theta} Q_\gamma(l)\gamma^l=0
$$
of the form in Lemma \ref{lem:sequences}.
Thus every coefficient polynomial vanishes.
In the expanded product we can therefore set $l=0$ in the polynomial factors and replace each exponential $\gamma^l$ by $z^{\omega(\gamma)}$ for an indeterminate $z$.
These substitutions respect products because $\omega$ is a homomorphism.
They send $T^{Nl}$ to $I$ and $A^{Nl}$ to
$$
    D(z)=\diag\bigl(z^{N\omega(\alpha_1)},\dots,z^{N\omega(\alpha_d)}\bigr).
$$
We conclude that in $\oF(z)$
$$
    \det(PD(z)i)\cdot\det\bigl(P(D(z)-I)i\bigr)=0 .
$$
The first factor is nonzero since its value at $z=1$ is $1$.
The second factor must therefore vanish.

To see why this is impossible, identify $U$ with its image in $V$ and extend scalars to $\oF(z)$.
Choose a nonzero constant vector $v$ spanning $\ker P$.
The matrix $D=D(z)$ has no diagonal entry equal to $1$, so $D-I$ is invertible.
Singularity of $P(D-I)i$ implies that $(D-I)^{-1}v\in U$.
Replacing $z$ by $z^{-1}$ gives $(D^{-1}-I)^{-1}v\in U$ as well.
But
$$
    (D-I)^{-1}+(D^{-1}-I)^{-1}=-I ,
$$
so $v\in U$, contrary to $Pi=I$.
This proves \eqref{eq:product}, and hence Theorem \ref{thm:Z} in this case.

\section{Periodic maps}\label{sec:periodic}

\subsection{Algebraic extensions of finite fields}
Let $F$ be algebraic over $\Fp$ and not algebraically closed.
The roots of unity of prime power order have unbounded degrees over $F$.
Indeed, any finite extension of $F$ is obtained by adjoining a finite field, so it is cyclic.
If the degrees in question were at most $b$, the compositum of any finite number of the corresponding cyclic extensions would have cyclic Galois group of exponent dividing $b!$, hence degree at most $b!$.
Since every nonzero element of $\oF$ is a product of roots of unity of prime power order, this would give $[\oF:F]\le b!$, contradicting Lemma \ref{lem:fields}.

Choose $\alpha$ of order $q^s$ for a prime $q\ne p$ with $[F(\alpha):F]=n+1\ge2$.
For any $T\in\GL_n(F)$ there exists $k\ge1$ such that $T^k=I$ but $\alpha^k\ne1$.
In fact, let $M$ be the least common multiple of the orders of the eigenvalues of $T$.
If $q^s$ divided $M$, it would divide the order of some eigenvalue $\lambda$.
Then $\alpha\in F(\lambda)$, although $[F(\lambda):F]\le n$.
Thus we can take $k=Mp^u$ with $p^u\ge n$ to kill the unipotent part as well.

It remains to choose the compressions of nonidentity powers so that they have no nonzero fixed vectors.

\begin{lemma}\label{lem:nofixed}
    Let $V$ be a finite extension of $F$ of degree $n+1\ge2$, let $U\subset V$ be a hyperplane over $F$ and let $\beta\in V\setminus\{0,1\}$.
    If $F$ has two elements, assume also that $\beta$ has degree at least $3$ over $F$.
    Then the multiplication by $\beta$ has a compression $A'\in\GL(U)$ such that $A'-I$ is invertible.
\end{lemma}

\begin{proof}
    Let $K=U\cap\beta^{-1}U$.
    If $K=U$, then $A'$ is the multiplication by $\beta$ on $U$, and $\beta-1\ne0$.
    Otherwise $U=K\oplus Fu$ for some $u\in U$.
    We need to choose $A'u=w\in U$ such that
    $$
        w\notin\beta K\qquad\text{and}\qquad w\notin u+(\beta-1)K .
    $$
    These sets are a linear and an affine hyperplane in $U$, because $\beta$ and $\beta-1$ are nonzero.
    If $F$ has more than two elements, they do not cover $U$.
    If $F$ has two elements and they cover $U$, then they are complementary, so $\beta K=(\beta-1)K$.
    Then $x=\beta x-(\beta-1)x\in\beta K$ for every $x\in K$, hence $K=\beta K$.
    So $K$ and $V$ are vector spaces over $F(\beta)$, and the degree of $\beta$ divides $\dim_FV-\dim_FK=2$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:periodic} over algebraic extensions of finite fields]
    Let $\alpha$ be a root of unity of prime power order $q^s$ and of degree $n+1\ge2$ over $F$.
    As shown above, such elements exist for infinitely many $n$.
    If $F$ has two elements, we take $q=5$.
    Then the degree of $\alpha$ is the order of $2$ modulo $5^s$, which is unbounded since no fixed integer $2^b-1$ with $b>0$ is divisible by all $5^s$.
    Moreover, every $\beta=\alpha^k\ne1$ has degree at least $4$, because its order is divisible by $5$.

    Let $\varphi(k)=I$ if $\alpha^k=1$, and otherwise let $\varphi(k)$ be the compression of $\alpha^k$ from Lemma \ref{lem:nofixed}, chosen so that it depends only on $\alpha^k$.
    Then $\varphi$ is periodic and $\df(\varphi)\le2/n$.
    If $\psi(k)=T^k$ is a representation of dimension $n$, then for some $k\ge1$ we have $T^k=I$ and $\alpha^k\ne1$.
    So $\varphi(k)-\psi(k)=\varphi(k)-I$ is invertible.
    This also completes the proof of Theorem \ref{thm:Z}, with $\rho(k)$ given by multiplication by $\alpha^k$.
\end{proof}

\subsection{Number fields}

\begin{proof}[Proof of Theorem \ref{thm:periodic} over number fields]
    Let $p\ge5$ be a prime number which does not ramify in $F$ and let $n=p-2$.
    Let $\zeta$ be a primitive $p$-th root of unity.
    Since $p$ is unramified, it has valuation one at any prime of $F$ above $p$.
    The polynomial $((X+1)^p-1)/X$ is Eisenstein at such a prime.
    Hence $V=F(\zeta)$ has degree $p-1=n+1$ over $F$.
    Let $U$ be the span of $1,\zeta,\dots,\zeta^{n-1}$ over $F$, and let $B\in\GL(U)$ be defined by
    $$
        B\zeta^j=\zeta^{j+1}\quad(0\le j\le n-2),\qquad B\zeta^{n-1}=-1 .
    $$
    It is a compression of the multiplication by $\zeta$.
    Its characteristic polynomial is $X^n+1$, so $\det(I-B)=2$.
    Let $\varphi$ have period $p$, with $\varphi(0)=I$, $\varphi(1)=B$, and let $\varphi(k)$ be any compression of $\zeta^k$ for $2\le k\le p-1$.
    By Lemma \ref{lem:compression}, $\df(\varphi)\le2/n$.

    Fix $T\in\GL_n(F)$ and let $\Lambda$ be the multiplicative group generated by its eigenvalues.
    We claim that $\zeta\notin\Lambda$.
    Since $[F(\zeta):F]=p-1$, there is an automorphism $\tau$ of $\oF$ over $F$ with $\tau(\zeta)=\zeta^a$ for a generator $a$ of $(\Z/p\Z)^\times$.
    Let $m_1,\dots,m_s$ be the cycle lengths of its permutation of the distinct eigenvalues of $T$.
    On a multiplicative group the endomorphism $\tau^m-1$ sends $x$ to $\tau^m(x)/x$.
    The product of commuting endomorphisms
    $$
        \prod_{j=1}^s(\tau^{m_j}-1)
    $$
    kills every eigenvalue and hence all of $\Lambda$.
    On $\zeta$ it acts by the exponent $\prod_j(a^{m_j}-1)$, which is nonzero modulo $p$ since each $m_j\le n<p-1$.
    This proves the claim.

    In particular, raising to the power $p$ is injective on $\Lambda$.
    Expanding in a Jordan basis gives a finite sum
    $$
        f(k)=\det(B-T^k)=\sum_{\gamma\in\Lambda}Q_\gamma(k)\gamma^k
    $$
    with polynomial coefficients over $\oF$.
    If $f(1+pl)=0$ for every $l\ge0$, then Lemma \ref{lem:sequences} applied to the distinct bases $\gamma^p$ gives $\gamma Q_\gamma(1+pX)=0$ identically for each $\gamma$.
    In characteristic zero this implies $Q_\gamma=0$, contradicting $f(0)=\det(B-I)\ne0$.
    Thus $\varphi(k)-T^k=B-T^k$ is invertible for some $k\equiv1\pmod p$.
    The flexible estimate follows from Lemma \ref{lem:compression} for multiplication by the powers of $\zeta$.
    Only finitely many primes ramify in $F$, so these dimensions are unbounded.
\end{proof}

In this proof the map $\varphi$ is chosen before the comparison representation $\psi(k)=T^k$.
The representation $\psi$ need not be periodic.
After an extension of scalars to $\C$ the map $\varphi$ is no longer far from representations.
By part (1) of Theorem \ref{thm:criterion} it is at strict distance at most $4/n$ from a representation over $\C$.

\section{Questions}

By Theorems \ref{thm:Z} and \ref{thm:closed}, the problem of strict uniform stability of $\Z$ is reduced to the following question.

\begin{question}
    Is $\Z$ flexibly uniformly stable over algebraically closed fields and over real closed fields?
\end{question}

For fields of the other types, our constructions leave the flexible problem open as well.
Our examples are close to representations of dimension larger by one.

\begin{question}
    Are the finite cyclic groups strictly uniformly stable over $\C$ with a common choice of $\delta$ for each $\varepsilon$?
\end{question}

\begin{question}
    Let $\Gamma$ have irreducible representations of unbounded dimensions over $F$.
    Are there maps $\varphi_j\colon\Gamma\to\GL_{n_j}(F)$ with $\df(\varphi_j)\to0$ whose strict distances from all representations tend to $1$?
\end{question}

Part (2) of Theorem \ref{thm:criterion} gives a sequence for which the lower limit of the distances is at least $1/2$.
For $\Gamma=\Z$ the answer is positive by Theorem \ref{thm:Z}.

\end{document}